\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{An Explicit Lower Bound for the Rotation Distance of Collatz Cycles}
\author{Sami Gashi}
\date{23 December 2026}
\usepackage[T1]{fontenc}
\usepackage[scale=0.91]{tgheros}
\usepackage{newpxtext}
\usepackage{amsmath,amsthm,mathtools,newpxmath}
\usepackage[letterpaper,top=0.98in,bottom=1.03in,left=1.15in,right=1.15in,headheight=24pt,headsep=19pt,footskip=32pt]{geometry}
\usepackage{microtype,booktabs,xcolor,enumitem,fancyhdr,array}
\usepackage[unicode]{hyperref}
\definecolor{ink}{HTML}{152B3A}
\definecolor{accent}{HTML}{00635F}
\definecolor{graytext}{HTML}{485F6B}
\definecolor{rulegray}{HTML}{B2C6C8}
\definecolor{wash}{HTML}{EFF6F5}
\hypersetup{pdftitle={An Explicit Lower Bound for the Rotation Distance of Collatz Cycles},
 pdfsubject={Number theory. Preprint},pdfauthor={Sami Gashi},
 pdfkeywords={Collatz cycles, rotation distance, Diophantine approximation, Lean 4},colorlinks=true,
 linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true}
\newcommand{\smallcapline}[1]{{\sffamily\fontsize{8.2}{10}\selectfont\bfseries #1}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\setlist[itemize]{noitemsep,topsep=3pt,leftmargin=16pt}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,leftmargin=20pt}
\renewcommand{\arraystretch}{1.17}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.2ex plus -.2ex minus -.1ex}{.7ex}
{\normalfont\sffamily\fontsize{16}{18}\selectfont\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.65ex}{.45ex}
{\normalfont\sffamily\fontsize{11.9}{14}\selectfont\bfseries\color{accent}}}
\renewcommand{\@seccntformat}[1]{\textcolor{accent}{\csname the#1\endcsname}\hspace{.65em}}
\makeatother

\newcommand{\key}[1]{\textcolor{ink}{\textbf{#1}}}
\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\newtheoremstyle{paper}{5pt}{4pt}{\normalfont}{}{\sffamily\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathSizes{10}{10}{8}{6}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2.5pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{first}
{\color{accent}\smallcapline{NUMBER THEORY\enspace / \enspace FORMALIZED MATHEMATICS}\hfill
 \color{graytext}\smallcapline{PREPRINT}}\par
\vspace{5pt}
{\color{accent}\hrule height 1.5pt}
\vspace{11pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont
An Explicit Lower Bound for the\\[2pt] Rotation Distance of Collatz Cycles\par}
\vspace{6pt}
{\sffamily\bfseries\large Sami Gashi\hfill
 \normalfont\sffamily\small\color{graytext}23 December 2026\par}
\vspace{-2pt}
{\sffamily\small\color{graytext}Independent Researcher\hfill
 \href{https://orcid.org/0009-0001-8811-0399}{ORCID\enspace 0009-0001-8811-0399}\par}
\vspace{14pt}
\begingroup\small
\key{Abstract.}
Record the number of halvings between successive odd inputs of a positive Collatz cycle.
Let $a$ count the odd inputs in a least period. For each integer $s\ge1$ we prove that if a proper rotation changes at most $s$ letters, then $a\le 2^{2^{2^{92s}}}$. For $a>2$ the minimum distance is therefore at least the third iterated binary logarithm of $a$ divided by $92$. The bound allows arbitrary rotation order and arbitrary sizes of the changes. We compare two traversals over repeated turns, recording the common affine offset once per block occurrence. A quotient by relations of bounded height lets us count independent suffix forms at each $3$-adic threshold. An effective Subspace Theorem then produces a relation too short to survive in the quotient. The accompanying Lean~4 proof establishes the bound on the odd count from the ordinary iteration rule.\par
\endgroup
\vspace{9pt}
\section{Statement and scope}\label{intro}
For $n$ a positive integer, let $C(n)=3n+1$ if $n$ is odd and $C(n)=n/2$ if $n$ is even.
Suppose $k$ is the least positive integer with $C^k(n)=n$. Let $a$ count the odd inputs among $C^t(n)$ for $0\le t<k$, and put $b=k-a$.
Starting with the first odd input at or after time zero, list the odd inputs in cyclic order as $x_0,\ldots,x_{a-1}$. Write
\[
 3x_i+1=2^{e_i}x_{i+1},\qquad x_a=x_0.
\]
Each $e_i$ counts the halvings before the next odd input. For $0<j<a$ let
\[
 d(j)=\#\{0\le i<a:e_i\ne e_{(i+j)\bmod a}\},\qquad
 d_{\min}=\min_{0<j<a}d(j)\quad(a\ge2).
\]
\begin{theorem}\label{main}
For every integer $s\ge1$ and every integer $j$ with $0<j<a$,
\begin{equation}\label{tower}
 d(j)\le s\quad\Longrightarrow\quad a\le 2^{\,2^{\,2^{92s}}}.
\end{equation}
\end{theorem}
A change of any size counts once. The estimate requires no restriction on how the changed positions are arranged or on $\gcd(a,j)$.

The proof gives a quantitative answer to the growth question in Armstrong's \emph{Collatz} notebook \cite{armgrowth}. The closely related draft \cite{fixed} proposes qualitative finiteness for every fixed $s$. We discuss the common method and the differences in Section~\ref{prior}.
\clearpage
\subsection{Consequences for the circular word}
We write $\log$ for the binary logarithm and $\ln$ for the natural logarithm.
Changing the starting phase rotates the word and preserves every $d(j)$.
For $a=1$ there is no proper shift and we leave $d_{\min}$ undefined.
\begin{corollary}\label{growth}
For $a\ge2$ one has $d_{\min}\ge2$. For $a>2$ one has, in addition,
\begin{equation}\label{rate}
  d_{\min}\ \ge\ \frac{\log\log\log a}{92}.
\end{equation}
In particular, the right side tends to infinity with $a$.
\end{corollary}
\begin{proof}
Lemma~\ref{tr:ordinary} rules out zero or one disagreement. Hence for each proper shift we may take $s=d(j)$ in Theorem~\ref{main}. If $a>2$, then $\log a>1$ and $\log\log a>0$. Applying the increasing function $\log$ three times gives $\log\log\log a\le92d(j)$. Minimize over $j$.
\end{proof}
For $a=2$ the only possible distance is $2$. At $a=3$ the logarithmic bound is negative and adds nothing. The rate is extremely slow. For example, \eqref{tower} rules out $d_{\min}\le s$ once $a$ is strictly above the displayed tower.

\begin{corollary}\label{finite}
For each fixed nonnegative integer $s$, the positive cycles admitting a proper shift with at most $s$ disagreements form an effectively enumerable finite set up to rotation. For $s\ge1$ their ordinary least periods satisfy $k\le 3\cdot 2^{2^{2^{92s}}}$.
\end{corollary}
\begin{proof}
There are no such cycles for $s\le1$. Otherwise let $M=2^{2^{2^{92s}}}$. We have $2\le a\le M$ and $a\le b\le2a$ by Theorem~\ref{main} and the one-turn calculation below. For each $a$ list all words of $a$ positive integers of sum at most $2a$. There are
\[
 \sum_{b=a}^{2a}\binom{b-1}{a-1}=\binom{2a}{a}
\]
such words, by choosing the internal cuts of a composition and summing. For a given word discard it if $2^b\le3^a$. Otherwise the only possible first odd input is
\[
 x_0=\frac{\displaystyle\sum_{i=0}^{a-1}3^{a-1-i}\,2^{e_0+\cdots+e_{i-1}}}
                 {2^b-3^a},
\]
by \eqref{tr:closure}, with empty sum zero. Require a positive odd integer, check the exact successive halving counts, the least return at $a+b$ and the shift condition, then identify rotations by choosing the least odd input as start. These finite tests include every eligible cycle and accept only genuine cycles.
\end{proof}
No assertion here guarantees a shift of bounded distance independently of the cycle. The theorem supplies no universal period ceiling. The tower bound by itself excludes no shorter cycles and says nothing about nonrepeating trajectories. The Collatz conjecture remains open.
\clearpage
\subsection{Earlier work and the question of effectiveness}\label{prior}

Santiago Armstrong's \emph{Collatz} notebook asks for an explicit function tending to infinity that bounds the minimum rotation distance from below \cite{armgrowth}. A second question asks for finiteness at each fixed cap, allowing an ineffective argument \cite{armq}. The period in those questions is the number of odd inputs. Every positive odd-only cycle expands by inserting the prescribed halvings, and a shorter ordinary return at an odd input would induce a shorter odd-only return. Conversely, compression of a least ordinary period gives distinct odd inputs and a primitive word by Lemma~\ref{tr:ordinary}. Thus Corollaries~\ref{growth} and~\ref{finite} use the period convention of the questions.

A proposal for the qualitative conclusion already appears in the draft of 15 December 2026 submitted by \texttt{ph4segl3dak} as pull request~317 \cite{fixed}. The methodological overlap is substantial. Both arguments compare paths in blocks, keep one copy of a common affine intercept, use monomials in powers of two from block boundaries and select bases in opposite weight orders. In both, suffixes increase the available rank at individual thresholds. Powers of two cancel between the real and $2$-adic factors, leaving a saving at $3$ for an application of the Subspace Theorem.

There is a difference in how the forms and their independence are obtained. The draft \cite[\S\S1--4]{fixed} considers adjacent stretches starting from a minimum and passes to subsequences on which fixed rational relations stabilize. It reserves an initial part of each matching run. This common past and an estimate for $3$-adic valuations give independence of two families on the remaining pieces. Extra powers of three organize the pieces into layers.

Here we work with one cycle. We follow both paths for $32$ complete turns and compare suffixes at every cut. We take the span of exact integral relations with bounded coefficients. A second, larger coefficient bound gives the same span. Separation of exponents gives independence for a family of differences. The rank of the remaining terms is measured modulo the endpoints and later blocks. The effective theorem bounds the height of a normal to a hyperplane through the individual point. This height bound is what makes the argument quantitative. The proof below does not require the validity of the proposed proof in \cite{fixed}.

\subsection{Related measures of complexity}

Paper~I \cite{paperI,paperIlean} gives a much smaller explicit bound for exactly five or six mismatches by an argument with finite certificates. The present argument treats all caps together. For the earlier conditional results on half-turns see \cite{arm6}. Other measures include the number of local minima \cite[\S1.5]{sdw}, the rotation distance of the binary parity word for the shortcut map \cite{shortcut}, and the sum of absolute changes of the halving counts \cite{variation}. The latter sum majorizes our mismatch count, but even one mismatch may contribute a large amount to it. A rotation on odd inputs need not correspond to a constant shift in a binary clock, because the intervening lengths vary.

The use of monomials, linear relations and ordered bases has a parallel in the treatment of moving targets by Grieve and Wang \cite[\S3.3]{gw}. Here the ambient space has explicitly bounded dimension, and both the coefficients defining its quotient and those of the resulting forms have explicit bounds.
\clearpage
\subsection{How a mismatch leads to a rank estimate}\label{guide}

An example illustrates the reason for putting the cut \emph{after} a mismatch. Consider the following two finite orbit segments. The labels above the arrows give the number of halvings after an odd step. These segments illustrate the algebra and are not assumed to lie on a common cycle.

\begingroup
\setlength{\unitlength}{1pt}
\begin{center}
\begin{picture}(416,98)
\put(89,0){\color{wash}\rule{92pt}{98pt}}
\put(199,0){\color{wash}\rule{92pt}{98pt}}
\put(135,86){\makebox(0,0){\color{accent}\smallcapline{AGREE}}}
\put(245,86){\makebox(0,0){\color{accent}\smallcapline{DIFFER}}}
\put(350,86){\makebox(0,0){\color{graytext}\smallcapline{AFTER TWO MOVES}}}
\put(0,55){\makebox(0,0)[l]{\sffamily\small First path}}
\put(0,19){\makebox(0,0)[l]{\sffamily\small Second path}}
\put(80,55){\makebox(0,0){$3$}}
\put(80,19){\makebox(0,0){$11$}}
\put(190,55){\makebox(0,0){$5$}}
\put(190,19){\makebox(0,0){$17$}}
\put(300,55){\makebox(0,0){$1$}}
\put(300,19){\makebox(0,0){$13$}}
\put(135,65){\makebox(0,0){$1$}}
\put(135,29){\makebox(0,0){$1$}}
\put(245,65){\makebox(0,0){$\color{accent}4$}}
\put(245,29){\makebox(0,0){$\color{accent}2$}}
\put(92,55){\makebox(86,0){$\xrightarrow{\hspace{74pt}}$}}
\put(92,19){\makebox(86,0){$\xrightarrow{\hspace{74pt}}$}}
\put(202,55){\makebox(86,0){$\xrightarrow{\hspace{74pt}}$}}
\put(202,19){\makebox(86,0){$\xrightarrow{\hspace{74pt}}$}}
\put(414,55){\makebox(0,0)[r]{$2^5\cdot 1=9\cdot3+\textcolor{accent}{5}$}}
\put(414,19){\makebox(0,0)[r]{$2^3\cdot13=9\cdot11+\textcolor{accent}{5}$}}
\end{picture}
\end{center}
\endgroup

The two denominators differ, but the numerator at a starting value $X$ is $9X+5$ on both paths. The $5$ comes from $3+2^1$ and uses just the first halving count. A block of any length has the same feature. In a long comparison the two paths may spend different numbers of halvings before a given block. Whether the totals agree or differ, rescaling the two identities by powers of two makes the coefficients of the current offset agree. After subtraction the offset disappears, and the result is nonzero because the starting states differ.

\key{Why work with formal rows?}
For one cycle every numerical quantity just described is rational. Its multiples by different powers of two are dependent over $\mathbb Q$. Instead, give each labeled quantity a coordinate and impose the span of those exact relations whose integer coefficients satisfy a prescribed bound. A large gap between exponents prevents a relation of this kind from identifying the needed translates. Section~\ref{dy:section} makes this precise by clearing a determinant.

\key{What if some coordinates are lost?}
At a cut, the two suffixes have a common term and a difference supported farther along the paths. Section~\ref{ss:bases} counts the independent differences first. It then counts what the common terms contribute modulo the later terms. The rank of the \emph{full} list of projected block axes is exactly the number of copies of the offset charged at the real place. The suffixes reach a sublist. Each omitted index can cost one further dimension without reducing this charge. We choose the shifts so that at most one percent of the list is omitted.

\key{Where does the bound enter?}
The estimates at the three places give a small product of normalized linear forms. If the period were too long, the point would also have large projective height. Section~\ref{ss:arithmetic} would then supply a nonzero relation on a basis with coefficients small enough that it was already imposed. Section~\ref{endgame} converts this contradiction into \eqref{tower}.
\clearpage
\section{Paired traversals of the cycle}\label{tr:section}

In a composition of odd moves, the constant term in the numerator
depends only on the halving counts before the last move. The denominator
uses all the counts. We exploit this by ending a block at each
disagreement with the shifted word. Two paths then share one additive
term per block, even if they have taken different numbers of ordinary
steps to get there.

\subsection{The ordinary period and the odd inputs}

An \emph{odd move} starts at an odd input and ends at the next odd input.
Write \(\alpha=\log 3\), so \(3/2<\alpha<2\) by \(8<9<16\).
Read the sequences \(x_i,e_i\) periodically, starting at the first odd
input at or after the chosen initial time.

\begin{lemma}\label{tr:ordinary}
For a positive cycle of least ordinary period \(k\), the \(a\) odd inputs
in a period are pairwise distinct, \(a\ge 1\), and
\begin{equation}\label{tr:period}
  k=a+b,\qquad 3^a<2^b\le 4^a,\qquad b\le 2a,\qquad k\le 3a .
\end{equation}
Every odd input satisfies \(\log x_i\le 5a\).
For every \(0<j<a\) one has \(d(j)\ge 2\).
\end{lemma}

\begin{proof}
A period consisting entirely of halvings would strictly decrease the
initial value. If states at ordinary times \(0\le h<\ell<k\) agreed, another
\(k-\ell\) steps would give a return at time \(k-(\ell-h)\), contrary to
minimality. In particular the odd inputs are distinct.

The \(k\) consecutive inputs starting at \(x_0\) are a cyclic permutation
of those in the original period, even when the initial state is even.
Each odd move takes one step \(x_i\mapsto 3x_i+1\) followed by exactly
\(e_i\ge 1\) halvings. These moves partition the \(k\) steps from \(x_0\)
back to itself, giving \(b=\sum_{i=0}^{a-1}e_i\) and
\[
   2^{e_i}x_{i+1}=3x_i+1,\qquad
   2^b=\prod_{i=0}^{a-1}(3+1/x_i).
\]
Each factor belongs to \((3,4]\), proving \eqref{tr:period}.

For a starting index \(p\) put \(F_p(w)=\sum_{t=0}^{w-1}e_{p+t}\).
Iterating the odd move gives
\begin{equation}\label{tr:affine}
  2^{F_p(L)}x_{p+L}
  =3^L x_p+\sum_{w=0}^{L-1}3^{L-1-w}2^{F_p(w)} .
\end{equation}
Indeed, appending one move multiplies the right side by \(3\) and
adds \(2^{F_p(L)}\). Setting \(L=a\) yields
\begin{equation}\label{tr:closure}
  (2^b-3^a)x_p=\sum_{w=0}^{a-1}3^{a-1-w}2^{F_p(w)} .
\end{equation}
The coefficient on the left is a positive integer. Since
\(F_p(w)\le w+(b-a)\) for \(0\le w\le a\), the right side is at most
\(2^{b-a}(3^a-2^a)\le 2^{3a}\), which suffices for the stated bound.
If \(d(j)=0\), the right sides for \(p=0,j\) agree and force
\(x_0=x_j\). A single mismatch is also impossible since the two words
have equal sums.
\end{proof}

Least period matters here. Reading \(1,4,2\) through \(r>1\) returns
would give \(r\) copies of the halving count \(2\) and distance zero at
shift one.

\subsection{Cuts after disagreements}

Fix a proper shift \(j\) with \(d(j)\le s\). Choose \(1\le\sigma\le a\)
so that \(e_{\sigma-1}\ne e_{\sigma-1+j}\). Compare the paths
\[
  y_{r,t}=x_{\sigma+rj+t},\qquad \varepsilon_{r,t}=e_{\sigma+rj+t},
  \qquad r\in\{0,1\}.
\]
Thus \(t\) counts odd moves along each path. At every \(t\) the two
states differ by Lemma~\ref{tr:ordinary}. Follow both paths for
\[
  q=32 \quad\text{turns},\qquad A=qa \quad\text{odd moves},
  \qquad B=qb \quad\text{halvings}.
\]
The repetition will allow the gain from each turn to accumulate while
only two final endpoints contribute to the product estimate.

Cut both paths immediately after each move \(t\) for which
\(\varepsilon_{0,t}\ne \varepsilon_{1,t}\). The last move of each turn is such a move.
From here on let \(n\) denote the number of blocks. In units of odd moves
the boundaries are
\[
   0=t_0<t_1<\dots<t_n=A,\qquad n=q\,d(j)\le qs.
\]
Block \(i\), for \(1\le i\le n\), consists of the moves
\(t_{i-1}\le t<t_i\). Put
\[
\begin{aligned}
   L_i &= t_i-t_{i-1}, & v_i&=A-t_i,\\
   u_{ir}&=\sum_{0\le t<t_{i-1}}\varepsilon_{r,t}, &
   X_{ir}&=y_{r,t_{i-1}} .
\end{aligned}
\]
Here \(v_i\) counts odd moves strictly after block \(i\), and \(u_{ir}\)
counts halvings strictly before it on path \(r\). At the final boundary
write \(u_{n+1,r}=B\) and \(X_{n+1,r}=Z_r=y_{r,A}=X_{1r}\).
The intervals \((v_i,v_i+L_i]\) partition \((0,A]\) in reverse order.

Each turn repeats the cut pattern and contributes \(b\) halvings on each
path. In particular
\begin{equation}\label{tr:prefix}
  u_{ir}=f b+u_{hr}
  \quad\text{if}\quad i=f\,d(j)+h,\qquad
  0\le f\le 31,\quad 1\le h\le d(j).
\end{equation}
Since \(u_{1r}=0\), the first turn of each path contributes at most \(s-1\)
nonzero prefix totals. This will control the number of shifts needed
even when the individual halving counts are large.

\subsection{A common offset}

For \(0\le w<L_i\), define
\[
  \pi_i(w)=\sum_{t=0}^{w-1} \varepsilon_{r,t_{i-1}+t}.
\]
All the moves in this sum precede the last move of the block. Hence
\(\pi_i(w)\) is independent of \(r\). Set
\[
   C_i=\sum_{w=0}^{L_i-1}3^{L_i-1-w}2^{\pi_i(w)},\qquad
   E_i=\pi_i(L_i-1)-(L_i-1),\qquad D_i=3^{v_i}C_i.
\]
For a one-move block these formulas give \(C_i=1\) and \(E_i=0\).
By \eqref{tr:affine} both paths satisfy
\begin{equation}\label{tr:block}
  2^{u_{i+1,r}-u_{ir}}X_{i+1,r}=3^{L_i}X_{ir}+C_i .
\end{equation}

\begin{lemma}\label{tr:offsets}
The common offsets and the endpoints satisfy
\begin{align}
  \log C_i &\le \alpha L_i+E_i, &
  \sum_{i=1}^n E_i &\le q(b-a)\le qa, \label{tr:cost}\\
  \log D_i &\le 3qa, &
  \log Z_r &\le 5a. \label{tr:size}
\end{align}
\end{lemma}
\begin{proof}
On either path \(E_i\) sums \(\varepsilon_{r,t}-1\) over all moves of block \(i\)
except the last. These summands are nonnegative, so \(\pi_i(w)\le w+E_i\)
and the total of the \(E_i\) is at most \(B-A\). Thus
\[
   1\le C_i\le 2^{E_i}\sum_{w=0}^{L_i-1}3^{L_i-1-w}2^w
       =2^{E_i}(3^{L_i}-2^{L_i}).
\]
This gives \eqref{tr:cost}. Now
\(\log D_i\le\alpha(v_i+L_i)+E_i\le 3qa\), and the endpoint estimate
follows from Lemma~\ref{tr:ordinary}.
\end{proof}

\subsection{Aligning the two suffixes}

Multiply \eqref{tr:block} by \(2^{u_{ir}}3^{v_i}\).
Since \(v_i+L_i=A-t_{i-1}\), the difference between the quantities
\(2^{u_{h r}}3^{A-t_{h-1}}X_{h r}\) at \(h=i+1\) and \(h=i\)
is \(2^{u_{ir}}D_i\). Summing to the last block gives
\begin{equation}\label{tr:tail}
   2^B Z_r-\sum_{h=i}^n 2^{u_{hr}}D_h
      =2^{u_{ir}}3^{v_i+L_i}X_{ir}.
\end{equation}
At \(i=1\) the right side is \(3^A Z_r\). For a general cut it contains
the state at the \emph{start} of block \(i\). Directly subtracting the
two suffixes would leave a term \((2^{u_{i1}}-2^{u_{i0}})D_i\).
To cancel this term for arbitrary prefixes, multiply the identity on
path \(r\) by \(2^{B-u_{ir}}\). We allow a further common shift \(2^m\)
so that we can use many copies of this cancellation.

Give each occurrence \(D_i\) its own label shared by both paths, and
give \(Z_0,Z_1\) separate labels. Equal numerical values do not identify
labels. Write \([z,Y]\) for a formal symbol with evaluation
\(\operatorname{ev}[z,Y]=2^zY\), where \(Y\) is a label and \(z\) a
nonnegative integer. Extend evaluation linearly over \(\mathbb Q\).
For \(m\ge 0\) integral, form the full row and its suffix
\begin{equation}\label{tr:rows}
\begin{aligned}
 T_{irm}&=[m+2B-u_{ir},Z_r]
     -\sum_{h=1}^n [m+B-u_{ir}+u_{hr},D_h],\\
 W_{irm}&=[m+2B-u_{ir},Z_r]
     -\sum_{h=i}^n [m+B-u_{ir}+u_{hr},D_h].
\end{aligned}
\end{equation}
These use the multiplier \(2^{m+B-u_{ir}}\) for both the full identity
and the identity starting at \(i\) in \eqref{tr:tail}. Consequently
\begin{equation}\label{tr:suffix}
\begin{aligned}
  \operatorname{ev}T_{irm}&=2^{m+B-u_{ir}}3^A Z_r,\\
  \operatorname{ev}W_{irm}&=2^{m+B}3^{v_i+L_i} X_{ir}.
\end{aligned}
\end{equation}
In particular every full row evaluates to a positive integer divisible
by \(3^A\).

The term with \(h=i\) in either suffix is exactly \(-[m+B,D_i]\).
Thus \(\Delta_{im}=W_{i0m}-W_{i1m}\) uses only the endpoints and labels
\(D_h\) with \(h>i\), and
\begin{equation}\label{tr:pair}
   \operatorname{ev}\Delta_{im}
    =2^m \bigl(2^B3^{v_i+L_i}(X_{i0}-X_{i1})\bigr)\ne 0 .
\end{equation}
The factor in parentheses is fixed as \(m\) varies, including when
\(u_{i0}\ne u_{i1}\). This separates two tasks in the proof. The
cancellation is formal, while the nonzero evaluation will let us prove
independence after taking a suitable quotient.

The shifts added to \(m\) in \eqref{tr:rows}, together with \(a\) for
the later height estimate, form the set
\begin{equation}\label{tr:generators}
  \mathcal G=\{a\}\cup\{2B-u_{ir}\}_{i,r}
        \cup\{B-u_{ir}+u_{hr}\}_{i,h,r}
        \subseteq [0,4qa]\cap\mathbb Z .
\end{equation}
Here \(1\le i,h\le n\) and \(r\in\{0,1\}\). The bound follows from
\(0\le u_{ir}\le B\le 2qa\). Taking \(h=i\) shows \(B\in\mathcal G\).
\clearpage
\section{Dyadic shifts and bounded relations}\label{dy:section}

We will use many of the differences \(\Delta_{im}\) from
\eqref{tr:pair} at once. Even two of their values are rationally
dependent, so we work with the rows themselves, imposing only
relations generated by small integral ones.
We need shifts far enough apart to give independence in this space.
We also need almost every shift, after translation by any generator
in \eqref{tr:generators}, to lie close to a chosen shift. We will
correct the resulting change in exponent exactly in the coefficients.

\subsection{Counting shifts and choosing representatives}

For a positive integer \(x\), write
\(\operatorname{bits}(x)=1+\lfloor\log_2 x\rfloor\).
With \(q=32\) as above, set
\begin{equation}\label{dy:parameters}
 g=2s,\qquad p=4096g,\qquad W=2^{38g},\qquad
 D=(qs+2)W,\qquad t=4qp+3q+5.
\end{equation}
Here \(W\) bounds the number of shifts and \(D\) bounds the number of
coordinates.  We fix all further cutoffs before choosing the shifts.
For positive integers \(c,y\), put
\begin{equation}\label{dy:cutoffs}
 \begin{gathered}
  \Omega = 2^{20(D+1)^2},\qquad R(c)=\Omega^{D+3}c,\qquad
  C_* = \Omega^{(D+3)(W^2+1)},\\
  J(y)=10(D+1)^2\bigl(y+\operatorname{bits}(D)+1\bigr),\qquad
  T_* = 2^{(16(3D+1))^{3D+37}\,t^4\,\operatorname{bits}(2t)^3}.
 \end{gathered}
\end{equation}
The number \(C_*\) controls the separation and the coefficient
heights.  The factor \(T_*\) will enter through the effective Subspace
Theorem.  From now on suppose, for a contradiction, that
\begin{equation}\label{dy:large}
 a>B_*,\qquad B_*=64C_*T_*.
\end{equation}

Let \(S_\ell\) be the set of sums of at most \(\ell\) elements of
\(\mathcal G\), allowing repetitions and the empty sum.  We claim that
\begin{equation}\label{dy:count}
 |S_p|\le W < (100/99)^{p-1},\qquad
 S_p\subseteq [0,4qpa].
\end{equation}
The interval follows from \eqref{tr:generators}.  For the count, take
the numbers \(a,b\) and the nonzero first-turn prefixes on each path.
There are at most \(2+2(s-1)=g\) numbers on this list.
By \eqref{tr:prefix}, every generator other than \(a\) has one of the
forms
\[
 (64-f)b-u,\qquad (32-f+f')b-u+u',
 \qquad 0\le f,f'\le31,
\]
where each of \(u,u'\) is zero or a listed prefix.  Thus \(66\)
signed summands from the list suffice for each generator, allowing
zero as padding.  A sum in \(S_p\) can be specified by a multiset of
size \(66p\) from at most \(2g+1\) choices including zero.  Different
multisets may give the same sum.  It follows that
\[
 |S_p|\le \binom{66p+2g}{2g}
 \le (3\cdot135169)^{2g}\le 2^{38g}.
\]
Indeed, \((66p+2g)/(2g)=135169\), and for \(1\le K\le N\)
the binomial theorem gives
\(\binom NK(K/N)^K\le(1+K/N)^N\le\exp(K)<3^K\).
Finally \((100/99)^{100}>1+100/99>2\) and
\(p-1\ge100\cdot38g\), proving \eqref{dy:count}.

The next lemma compares two successive levels, as in the comparison
of monomial dimensions in \cite[\S3]{fixed}. Here we count separated
representatives of the exponents in \(S_\ell\).

\begin{lemma}[Separated representatives]\label{dy:shifts}
One can choose an integer \(c\ge1\) with \(R(c)\le C_*\), sets
\(\{0,a\}\subseteq I\subseteq S\subseteq S_p\), and a map
\(\rho\) from the nonnegative integers to \(S\) such that, writing
\(e=|S|\),
\[
 2\le e\le W,\qquad 100|I|\ge99e,\qquad
 |m-m'|>R(c)\quad(m,m'\in S,\ m\ne m').
\]
For each \(\gamma\in\mathcal G\), the map
\(m\mapsto\rho(m+\gamma)\) is injective on \(I\), and
\(\lvert m+\gamma-\rho(m+\gamma)\rvert\le c\) for \(m\in I\).
\end{lemma}

\begin{proof}
Starting at \(c=1\), form \(W^2+1\) successive disjoint intervals
\((c,R(c)]\), replacing \(c\) by \(R(c)\) at each step.  The final
right endpoint is \(C_*\).  At most \(W^2\) distances occur between
pairs in \(S_p\).  Fix an interval containing none of them and put
\(R=R(c)\), so \(2c<R<a\) by \eqref{dy:cutoffs} and \eqref{dy:large}.

Start with \(H_1=\{0,a\}\subseteq S_1\).  For \(\ell=2,\ldots,p\),
extend \(H_{\ell-1}\) to a maximal subset \(H_\ell\) of \(S_\ell\)
with all distinct points more than \(R\) apart.  Each point of
\(S_\ell\) lies within \(R\) of \(H_\ell\) by maximality, hence within
\(c\) by the empty interval.  For some \(\ell\) in this range,
\(100|H_{\ell-1}|\ge99|H_\ell|\), since otherwise
\(|H_p|>(100/99)^{p-1}\), contrary to \eqref{dy:count}.
Take \(I=H_{\ell-1}\) and \(S=H_\ell\).
For \(z\in S_\ell\) let \(\rho(z)\) be the unique representative in
\(S\) within \(c\) of \(z\), and put \(\rho(z)=0\) elsewhere.
If \(m\in I\) then \(m+\gamma\in S_\ell\).  A collision for a fixed
\(\gamma\) would place two distinct elements of \(I\) within \(2c\)
of one another, which proves injectivity.
\end{proof}

\subsection{The quotient by bounded relations}

Fix \(c,I,S,\rho\) from Lemma~\ref{dy:shifts}.  Let \(F\) be the
rational vector space with basis
\[
 [m,Y]\qquad (m\in S,\quad Y\text{ a label in }D_1,\ldots,D_n,Z_0,Z_1).
\]
We call these basis vectors axes.  Even when two labels have equal
values, their axes are separate.  Thus \(N=\dim F=(n+2)e\le D\).
Evaluation is the linear map given by
\(\operatorname{ev}[m,Y]=2^mY\).

For \(m\in I\), convert the formal sums \eqref{tr:rows} to vectors
in \(F\) by the linear substitution
\begin{equation}\label{dy:replacement}
 [m+\gamma,Y]\longmapsto 2^{m+\gamma-m'}[m',Y],
 \qquad m'=\rho(m+\gamma).
\end{equation}
Retain the notation \(T_{irm},W_{irm},\Delta_{im}\) for the resulting
rows in \(F\).  All evaluations are unchanged.
In particular both suffixes use the same current term
\(-2^{m+B-\rho(m+B)}[\rho(m+B),D_i]\), and its index
\(\rho(m+B)\) ranges over \(|I|\) distinct elements of \(S\), since
\(B\in\mathcal G\).  The substitution is made on the formal summands
before passing to a quotient.  It requires no translation action on
the quotient.

If \(w\) is an axis or one of \(T_{irm},W_{irm},\Delta_{im}\),
its free coordinates satisfy
\begin{equation}\label{dy:cleared}
 2^c w\in\mathbb Z^N,\qquad \|2^c w\|_\infty\le 2^{2c+1}.
\end{equation}
Indeed, \(0\le c+m+\gamma-m'\le2c\) in \eqref{dy:replacement}.
Each label occurs at most once in one row of either path.
Taking a difference costs at most a factor of two.

For an integer \(y\ge1\) define
\[
 N_y=\operatorname{span}_{\mathbb Q}
 \{z\in\mathbb Z^N:\ \operatorname{ev}(z)=0,\ \|z\|_\infty\le 2^y\}
 \ \subseteq F .
\]
Here the bound is imposed on the generators of \(N_y\).  The span
itself allows arbitrary rational coefficients.

\begin{lemma}[A stable pair of bounds]\label{dy:stable}
There are \(h\ge3(c+1)\) and \(h'=\Omega h\) such that
\(N_h=N_{h'}\).  Writing \(J=J(h)\), we have
\begin{equation}\label{dy:budgets}
 \operatorname{bits}(D)\le D\le J<R(c)\le C_*,
 \qquad 2\cdot4^D(D+1)^2(1+J)\le h'.
\end{equation}
In \(V=F/N_h\), the evaluations of any basis consisting of images of
axes admit no nonzero integral relation whose coefficients all have
absolute value at most \(2^{h'}\).
\end{lemma}

\begin{proof}
Put \(h_\nu=3(c+1)\Omega^\nu\) for \(0\le\nu\le D+1\).  The subspaces
\(N_{h_\nu}\) are nested, so among \(D+1\) successive inclusions one
is an equality.  Take \(h=h_\nu\), \(h'=h_{\nu+1}\) at such a step.
The map \(\operatorname{ev}\) descends to \(V\).  A relation as in
the statement extends by zeros on the other axes to a generator of
\(N_{h'}\), hence vanishes in \(V\), contrary to basis independence.

To check the sizes, use \(\operatorname{bits}(D)\le D\) and
\(J(y)\le40(D+1)^3 y\) for \(y\ge1\).  Since \(D+1\le2^D\),
\[
 512\cdot4^D(D+1)^5\le 2^{9+7D}\le\Omega,\qquad
 2500(D+1)^3\le 2^{12+3D}<\Omega^2.
\]
Thus \(1+J\le41(D+1)^3h\) gives the second inequality in
\eqref{dy:budgets}.  Also \(h\le h_{D+1}\le6\Omega^{D+1}c\),
so \(D\le J\le240(D+1)^3\Omega^{D+1}c<R(c)\).
\end{proof}

\subsection{Coordinates and independence in the quotient}

Let \(d=\dim V\). We denote the images of axes and rows in \(V\)
by the same symbols as their lifts. A determinant bound will serve twice. For an
integral \(N\times N\) matrix with entries of magnitude at most \(2^h\),
the absolute determinant is at most \(N!\,2^{Nh}\).  Even with a further
factor \(2^c\), this gives
\begin{equation}\label{dy:det}
 2^c N!\,2^{Nh}\le 2^{c+D^2+Dh}\le 2^J
\end{equation}
by \(N\le D\), \(D\le 2^D\), \(c\le h\) and \eqref{dy:cutoffs}.

\begin{lemma}[Coordinates]\label{dy:coordinates}
In any basis of \(V\) consisting of images of axes, the coordinates
of the image of every \(w\) satisfying \eqref{dy:cleared} can be
written as \((z_1/Q,\ldots,z_d/Q)\) with integers \(Q,z_1,\ldots,z_d\)
such that \(1\le Q\le2^J\) and \(|z_i|\le2^J\) for all \(i\).
\end{lemma}

\begin{proof}
Lift the chosen basis to axes in \(F\) and adjoin a basis of \(N_h\)
selected from its defining generators.  These vectors form a basis
of \(F\) with integral entries of magnitude at most \(2^h\).  The same
bound holds for the entries of \(2^c w\), since \(2c+1\le h\).
Cramer's rule expresses its coordinates with the basis determinant
as a common denominator and replacement determinants as numerators.
Passing to \(V\) discards the coordinates on \(N_h\).  Dividing by
\(2^c\) multiplies the denominator by \(2^c\), so \eqref{dy:det}
gives the claim after adjusting the sign.
\end{proof}

\begin{lemma}[Independence of dyadic translates]\label{dy:independence}
Let \(M\subseteq S\) and \(w_m\in F\) for \(m\in M\) satisfy
\eqref{dy:cleared}.  If \(\operatorname{ev}(w_m)=u\,2^m\) for a
fixed \(u\in\mathbb Q\setminus\{0\}\), their images in \(V\) are
linearly independent over \(\mathbb Q\).
\end{lemma}

\begin{proof}
Set \(y_m=2^cw_m\).  Suppose there is a nontrivial dependence of their
images and let \(m_0\) be its least index with nonzero coefficient.
Then \(y_{m_0}\) is in the rational span of the defining generators
of \(N_h\) and the \(y_m\) with \(m>m_0\).  Select a basis of this
span from these vectors and complete it to a basis of \(F\) using
axes.  All its entries are integers of magnitude at most \(2^h\).
If \(\delta\) is the basis determinant, then
\(0<|\delta|\le2^J\) by \eqref{dy:det}.  By Cramer's rule,
\(\delta y_{m_0}\) is an integral combination of the selected vectors
in the span, since the coordinates on the added axes are zero.

Apply the linear functional
\(\operatorname{ev}/(2^cu\,2^{m_0})\) to this combination.
On the left we get \(\delta\).  On the right the generators of \(N_h\)
give zero and every \(y_m\) used gives \(2^{m-m_0}\).
By Lemma~\ref{dy:shifts} and \eqref{dy:budgets},
\(m-m_0>R(c)>J\).  Thus \(2^{J+1}\) divides \(\delta\), which is
impossible.
\end{proof}

For each fixed cut \(i\), \eqref{tr:pair} gives the nonzero common
factor required by Lemma~\ref{dy:independence} for
\((\Delta_{im})_{m\in I}\).  We therefore have \(|I|\) independent
differences in \(V\) at this cut.  Applying the lemma also to
\(([m,Z_0])_{m\in S}\) gives
\begin{equation}\label{dy:dimension}
 2\le e\le d\le D .
\end{equation}
The independence of differences is used separately at each cut.
\clearpage
\section{Weighted bases and the local product}\label{ss:bases}

Continue under the assumption \(a>64 C_*T_*\), with the quotient \(V\)
of dimension \(d\) constructed above. We will use two bases of \(V\).
The first consists of axes. Each retained axis \([m,D_i]\) contributes
a factor of at most \(3^{v_i}C_i\) to the product at \(\infty\) and \(2\).
At \(3\) we can also use full rows \(T_{irm}\), whose values are
divisible by \(3^A\). The point of changing basis is to recover both the
power \(3^{v_i}\) and the part of the bound on \(C_i\) coming from
\(3^{L_i}\), with enough divisibility left over to handle the remaining
factors.

\subsection{Two orders on the rows}

Give the indexed rows the following weights.
\[
 w([m,Z_r])=0,\qquad w([m,D_i])=v_i,\qquad w(T_{irm})=A.
\]
Weights belong to entries of the lists, so two entries may have the
same image in \(V\) and different weights. In each of the following
scans retain a row precisely when it increases the span of the rows
already retained.
\begin{itemize}
\item For \(\mathcal B\), scan just the axes in increasing order of
weight. Take the endpoint axes first, before the axes of \(D_n\),
which also have weight zero. The block labels occur in order
\(D_n,D_{n-1},\ldots,D_1\). Let \(d_i\) count the retained axes
of \(D_i\), so \(0\le d_i\le e\).
\item For \(\mathcal C\), scan all axes and all \(T_{irm}\) in
decreasing order of weight, with \(1\le i\le n\), \(r\in\{0,1\}\)
and \(m\in I\) for the full rows.
\end{itemize}
Break any remaining ties arbitrarily. After each step the retained rows
span the prefix already scanned, since a discarded row lies in their
span. Both scans therefore give bases, as the axes span \(V\).

We compare the two bases at successive weight thresholds, as in
\cite[\S4]{fixed}. Here the rank estimate at a threshold must account
for relations among endpoint and offset rows on a single cycle.

For \(1\le z\le A\) let \(P_z\) be the span of the axes of weight
less than \(z\), and \(Q_z\) the span of the axes of weight at least
\(z\) together with all the full rows. The counts of retained rows of
weight at least \(z\) in \(\mathcal B\) and \(\mathcal C\) are
\(d-\dim P_z\) and \(\dim Q_z\), respectively. Since \(P_z+Q_z=V\),
their difference, second minus first, is \(\dim(P_z\cap Q_z)\).
Write \(w(\mathcal B)\) and \(w(\mathcal C)\) for the sums of the
retained weights. Every weight is an integer between \(0\) and \(A\),
so counting it once at each threshold it reaches gives
\begin{equation}\label{ss:layers}
 w(\mathcal C)-w(\mathcal B)
   =\sum_{z=1}^{A}\dim(P_z\cap Q_z).
\end{equation}

A useful way to read \eqref{ss:layers} is to fix a single threshold. For that threshold the two independent sets counted by the scans need not consist of the same rows. The dimension formula measures exactly how much space is available both below the threshold using axes and above it using the enlarged list. It suffices to exhibit a large subspace in this intersection separately for each \(z\). No joint independence across different \(z\) is required.
\clearpage
\subsection{The rank at a single threshold}
\begin{lemma}\label{ss:rank}
For the unique block \(i\) with \(v_i<z\le v_i+L_i\),
\[
 \dim(P_z\cap Q_z)\ \ge\ 2|I|-e+d_i
                   \ \ge\ \tfrac{49}{50}e+d_i.
\]
\end{lemma}

\begin{proof}
The intervals in the statement partition the thresholds because
\(v_i=\sum_{\ell>i}L_\ell\) and \(\sum_i L_i=A\).
Write \(U_i\) for the span of the endpoint axes and the axes of all
\(D_\ell\) with \(\ell>i\). Thus \(P_z\) is the sum of \(U_i\) and
the span of the \(e\) axes of \(D_i\). In \(V/U_i\) these \(e\) axes
have rank exactly \(d_i\), by the order of the first scan. This uses
the convention on ties when \(i=n\).

Let \(M_i\) be the span of all \(W_{irm}\) for this \(i\), both paths
and \(m\in I\). Each suffix belongs to \(P_z\) by its support. To see
that it belongs to \(Q_z\), start with \(T_{irm}\) and remove the
terms belonging to \(\ell<i\) in \eqref{tr:rows}. Each such term is a
multiple of an axis of weight \(v_\ell\ge v_i+L_i\ge z\).
Thus \(M_i\subseteq P_z\cap Q_z\).

Consider the projection \(\pi\colon M_i\to V/U_i\). In the two suffixes
with the same \(m\) the term for \(D_i\) agrees. Consequently
\(\Delta_{im}\) lies in \(\ker\pi\). Lemma~\ref{dy:independence} gives
\(\dim\ker\pi\ge |I|\).
For the image, put \(m'=\rho(m+B)\). The term common to both paths gives
\[
 \pi(W_{i0m})=-2^{m+B-m'}\bigl([m',D_i]+U_i\bigr).
\]
The indices \(m'\) are distinct as \(m\) ranges over \(I\), by
Lemma~\ref{dy:shifts} applied to the generator \(B\). The projected
vectors may coincide or vanish. Still, deleting \(e-|I|\) entries
from the list of \(e\) projected axes can decrease its rank by at most
\(e-|I|\). The displayed factors are nonzero, so
\(\dim\pi(M_i)\ge d_i-(e-|I|)\).
Adding the kernel and image dimensions now gives the first inequality.
The second follows from \(100|I|\ge99e\).
\end{proof}

Each block accounts for exactly \(L_i\) thresholds. In particular,
\eqref{ss:layers} and Lemma~\ref{ss:rank} give
\begin{equation}\label{ss:gain}
 w(\mathcal C)-w(\mathcal B)
 \ \ge\ \sum_i L_i d_i+\tfrac{49}{50}Ae .
\end{equation}
The appearance of the actual \(d_i\) on the right is useful. If fewer
axes of \(D_i\) survive, the number of factors \(C_i\) in the product
at the first two places decreases by the same amount.

\begin{remark}[The possible loss under projection]
For example, consider the rank calculation with \(e=100\), \(|I|=99\) and \(d_i=7\). These numbers illustrate the inequality alone. The full list of projected axes has rank seven, and the list reached by the suffixes omits one entry. It therefore has rank at least six, even if the omitted entry was indispensable. The differences contribute another \(99\) dimensions in the kernel, for a total of at least \(105=98+7\). Counting \(99\) independent vectors in the image merely from distinct indices would be unjustified. It is the term \(7\) on the right of this last equality that will match the number of offset factors charged to this block.
\end{remark}
\clearpage
\subsection{The three local factors}

Order \(\mathcal B=(b_1,\ldots,b_d)\) and set
\[
 x=\bigl(\operatorname{ev}(b_1),\ldots,\operatorname{ev}(b_d)\bigr)
       \in\mathbb Z_{>0}^{\,d}.
\]
For \(u=\sum_j \lambda_j b_j\) in \(V\), write
\(\ell_u(y)=\sum_j\lambda_j y_j\), so \(\ell_u(x)=\operatorname{ev}(u)\).
Use the following families of linear forms.
\[
 \mathcal F_\infty=\mathcal F_2=(\ell_u)_{u\in\mathcal B},
 \qquad
 \mathcal F_3=(\ell_u)_{u\in\mathcal C}.
\]
The first two families are the coordinate forms. The third is also
linearly independent over \(\mathbb Q\), since its coefficient matrix
is a change of basis. With the ordinary real absolute value and the
normalizations \(|2|_2=1/2\), \(|3|_3=1/3\), put
\[
 P=\prod_{v\in\{\infty,2,3\}}\ \prod_{\ell\in\mathcal F_v}|\ell(x)|_v .
\]

\begin{lemma}\label{ss:saving}
The unnormalized product satisfies \(0<P<2^{-5ae}\).
\end{lemma}

\begin{proof}
The selected axes and full rows have positive integer values by
construction and \eqref{tr:suffix}, so \(P>0\). An axis \([m,Y]\)
selected for \(\mathcal B\) contributes at the first two places
\[
 |2^mY|_\infty\,|2^mY|_2=Y|Y|_2\le Y .
\]
There are at most \(2e\) endpoint axes, each with \(\log Z_r\le5a\)
by \eqref{tr:size}. The other axes contribute at most
\(3^{v_i}C_i\) each. At \(3\), every selected row \(u\) satisfies
\[
 |\ell_u(x)|_3\le 3^{-w(u)} .
\]
Indeed \(D_i=3^{v_i}C_i\), endpoint values are integral, and the
full rows evaluate to multiples of \(3^A\) by \eqref{tr:suffix}.
These estimates apply to the exact values after replacing exponents
by their representatives.

As \(w(\mathcal B)=\sum_i v_i d_i\), it follows from
\eqref{ss:gain} and \eqref{tr:cost} that
\begin{align*}
 \log P
 &\le 10ae+\sum_i d_i\log C_i
      -\alpha\bigl(w(\mathcal C)-w(\mathcal B)\bigr)\\
 &\le 10ae+\sum_i d_i(\alpha L_i+E_i)
      -\alpha\Bigl(\sum_i L_i d_i+\tfrac{49}{50}Ae\Bigr)\\
 &\le \bigl(10+q-\tfrac{49}{50}\alpha q\bigr)ae .
\end{align*}
Here \(\sum_i d_i E_i\le e\sum_i E_i\le eqa\).
With \(q=32\) and \(\alpha>3/2\) the coefficient is less than
\(42-(49/50)\cdot48=-126/25<-5\).
\end{proof}

This is where the repeated traversals enter the estimate. Every
occurrence contributes to the sum of the \(E_i\), whereas the two
final endpoints contribute at most \(10ae\) in all.

\clearpage
\section{From a small product to a short relation}\label{ss:arithmetic}

For a nonzero rational vector \(y\), let
\[
 \|y\|_v=\max_j |y_j|_v,\qquad
 \mathcal H(y)=\prod_v\|y\|_v ,
\]
where \(v\) runs over \(\infty\) and all primes, with
\(|p|_p=p^{-1}\) at each prime \(p\). The product formula makes this
height invariant under rescaling by a nonzero rational number.
For an integral vector with positive coordinate gcd \(G\), the finite
factors multiply to \(1/G\). In particular, \(\mathcal H(y)\) is the largest
absolute coordinate of a primitive integral representative of \(y\).

\subsection{The arithmetic input}

We need an explicit bound on the coefficients of a hyperplane through
one given point. A count of exceptional subspaces alone would give no
such bound. We state the specialization we use of the effective
Subspace Theorem in \cite{abc}.

\begin{theorem}[Effective Subspace Theorem over \(\mathbb Q\)]
\label{ss:effective}
Let \(d\ge2\) and \(t\ge1\) be integers, and let \(\eta\ge0\).
At each \(v\in\{\infty,2,3\}\) let \(\mathcal F_v\) be a family of
\(d\) linearly independent rational linear forms in \(d\) variables.
Let \(R_0\) be the number of distinct coefficient vectors in their
union. For each such vector \(\lambda\) suppose that
\(\ln \mathcal H(1,\lambda)\le\eta\). Put
\[
 \Theta(d,R_0,t)=
 2^{(16(d+R_0+1))^{3d+37}\,t^4\,\operatorname{bits}(2t)^3}.
\]
Suppose \(x\in\mathbb Q^d\setminus\{0\}\), \(H=\mathcal H(x)\), and
\begin{align}
 \prod_{v\in\{\infty,2,3\}}\ \prod_{\ell\in\mathcal F_v}
   \frac{|\ell(x)|_v}{\|x\|_v}
     &\le H^{-d-1/t},\label{ss:small}\\
 \ln H &\ge \Theta(d,R_0,t)(1+\eta+\ln 6).\label{ss:large}
\end{align}
Then there exists \(z\in\mathbb Z^d\setminus\{0\}\) with
\begin{equation}\label{ss:normal}
 z\cdot x=0,\qquad
 \|z\|_\infty\le \exp\bigl(4^d(d+1)^2(1+\eta)\bigr).
\end{equation}
\end{theorem}

\begin{proof}[Specialization]
Use \code{Theorems.schmidt_subspace_effective} in \cite{abc}
over \(\mathbb Q\), of degree one and discriminant one, in dimension
\(d\). Take the form set to be the union above, with its exact size
\(R_0\). There is one real place of multiplicity one. Use the two
finite places over \(2\) and \(3\), whose ideal norms give
\(\ln 2+\ln 3=\ln 6\). The finite absolute values have the normalization
used here. At any other finite place one can assign the coordinate
forms, since only the selected places enter the hypotheses.

Take the height parameter equal to \(\mathcal H(x)\) and the source's natural
number parameter equal to \(t-1\). Thus the excess in the exponent is
\(1/t\) and the binary length in the threshold is
\(\operatorname{bits}((1+1)t)\). This gives exactly
\eqref{ss:small} and \eqref{ss:large}. The theorem returns a nonzero
rational normal \(y\) with \(y\cdot x=0\) and
\(\ln \mathcal H(y)\le4^d(d+1)^2(1+\eta)\). Clearing denominators and dividing
by the coordinate gcd gives a primitive integral normal \(z\) with
\(\|z\|_\infty=\mathcal H(y)\), proving \eqref{ss:normal}.
\end{proof}

\subsection{The heights of the forms and the point}

Return to the point and forms of Section~\ref{ss:bases}. For a form
\(\ell\) with coefficient vector \(\lambda\), Lemma~\ref{dy:coordinates}
gives a common denominator \(Q\) with
\(1\le Q\le2^J\) and \(\|Q\lambda\|_\infty\le2^J\), since
\(\mathcal B\) is a basis of axes. This includes the coordinate forms
with \(Q=1\). Hence the required height, including the initial \(1\),
satisfies
\begin{equation}\label{ss:rows}
 \ln \mathcal H(1,\lambda)=\ln \mathcal H(Q,Q\lambda)\le J\ln 2\le J.
\end{equation}

\begin{lemma}\label{ss:point}
The height \(H=\mathcal H(x)\) satisfies
\[
 a-2J-\log D\le \log H\le ta,\qquad \ln H\ge a/4 .
\]
\end{lemma}

\begin{proof}
Every coordinate of \(x\) is \(2^mY\) for some \(m\le4qpa\).
By \eqref{tr:size}, \(\log Y\le 3qa\) for a block label and
\(\log Y\le5a\) for an endpoint. Since \(H\le\|x\|_\infty\), the upper
bound follows from \(t=4qp+3q+5\).

For the lower bound we must allow an arbitrarily large common
factor in the coordinates of \(x\). Divide by their gcd to obtain
\(x^\circ\in\mathbb Z^d\) with \(\|x^\circ\|_\infty=H\). Both
\([0,Z_0]\) and \([a,Z_0]\) are available, whether or not the first
scan retained them. For \(m\in\{0,a\}\) write \(\beta^{(m)}/Q_m\) for
the coefficient vector of \(\ell_{[m,Z_0]}\), with
\(\beta^{(m)}\in\mathbb Z^d\), \(\|\beta^{(m)}\|_\infty\le2^J\) and
\(1\le Q_m\le2^J\) as above. Their evaluation ratio is unchanged by
the division, so
\[
 2^a=\frac{Q_0(\beta^{(a)}\cdot x^\circ)}
               {Q_a(\beta^{(0)}\cdot x^\circ)} .
\]
The denominator is a nonzero integer because \(Z_0>0\), and the
numerator has absolute value at most \(d\,2^{2J}H\). This proves
the lower bound for \(\log H\) since \(d\le D\).
Finally, \(\log D\le D\le J<C_*\) and
\(a>64 C_*T_*\ge64 C_*\) give \(\log H\ge a/2\).
Using \(\ln 2\ge1/2\) proves \(\ln H\ge a/4\).
\end{proof}

\begin{proposition}\label{ss:contradiction}
For a positive cycle of least ordinary period and a proper shift \(j\)
with \(d(j)\le s\) for an integer \(s\ge1\), we have
\[
 a\le B_*=64 C_*T_* .
\]
\end{proposition}

\begin{proof}
We finish the contradiction under \(a>64 C_*T_*\). Because \(x\) is
integral, the omitted finite factors in its height are at most \(1\).
Thus
\[
 \|x\|_\infty\|x\|_2\|x\|_3\ge H .
\]
The denominator at each place occurs \(d\) times. Lemmas~\ref{ss:saving}
and~\ref{ss:point} give
\[
 \frac{P}{(\|x\|_\infty\|x\|_2\|x\|_3)^d}
 \le H^{-d}2^{-5ae}
 \le H^{-d-1/t},
\]
since \((\log H)/t\le a\le5ae\). This proves \eqref{ss:small}.

Use \(\eta=J\) by \eqref{ss:rows}. The forms at \(\infty\) and \(2\)
are identical, so the actual number \(R_0\) of distinct forms is at
most \(2d\). Since \(2\le d\le D\),
\[
 \Theta(d,R_0,t)\le \Theta(D,2D,t)=T_* .
\]
As \(1+J\le C_*\) and \(\ln 6\le5\), we have
\[
 \Theta(d,R_0,t)(1+J+\ln 6)
 \le 16 C_*T_* < a/4\le \ln H .
\]
This proves \eqref{ss:large}. Theorem~\ref{ss:effective} now gives a
nonzero integral relation \(z\cdot x=0\) with
\[
 \|z\|_\infty
 \le \exp\bigl(4^d(d+1)^2(1+J)\bigr)
 \le 2^{2\cdot4^D(D+1)^2(1+J)}
 \le 2^{h'} ,
\]
using \(\ln 2\ge1/2\) and \eqref{dy:budgets}.
The coordinates of \(x\) are evaluations of a basis of axes.
By Lemma~\ref{dy:stable} the relation, extended by zeros to all axes,
belongs to \(N_{h'}=N_h\). It therefore gives a nontrivial dependence
of that basis in \(V\), a contradiction.
\end{proof}
\clearpage
\section{The explicit growth rate}\label{endgame}

It remains to bound $B_*=64C_*T_*$. Counting first-turn prefixes keeps the dimension bound $D$ at most exponential in $s$, even though the shifts in \eqref{tr:generators} use pairs of cuts from many turns.

\begin{proof}[Proof of Theorem~\ref{main}]
The fixed rotation gives the paired paths of Section~\ref{tr:section}. Proposition~\ref{ss:contradiction} gives $a\le B_*$. Recall from \eqref{dy:parameters} that
\[
 g=2s\ge2,\qquad D=(16g+2)2^{38g},\qquad t=2^{19}g+101.
\]
In particular $W,t\le D$ and $D\ge64$. For $t$ use $2^{19}g+101\le2^{20}g$ and $38g\ge20$.
Also $16g+2\le 2^{3g}$, since this holds at $g=2$ and the left side grows by a factor less than two per increment of $g$. Thus
\begin{equation}\label{end:d}
 D\le2^{41g}.
\end{equation}

Using $D+1,D+3\le 2D$ and $W^2+1\le2D^2$ gives
\[
 \log C_* =20(D+1)^2(D+3)(W^2+1)\le 320 D^5.
\]
Since $D\ge64$, we have $16(3D+1)\le D^2$, $3D+37\le4D$ and
$\operatorname{bits}(2t)\le 2+\log D\le D$. Consequently
\[
 \log T_*=(16(3D+1))^{3D+37}\,t^4\,\operatorname{bits}(2t)^3
       \le D^{8D+7}\le D^{9D}.
\]
Now $6+320D^5\le D^7\le D^{9D}$, so
\begin{equation}\label{end:combined}
 \log B_*\le 6+320D^5+D^{9D}\le D^{10D}.
\end{equation}
Applying \eqref{end:d} to \eqref{end:combined} gives
\[
 \log\log B_*\le 10D\log D\le(410g)2^{41g}.
\]
Finally $410g\le 2^{5g}$ for all $g\ge2$. The base comparison is $820<1024$, and the left side at most doubles at each step while the right side grows by a factor of $32$. Hence
\[
 \log\log B_*\le2^{46g}=2^{92s},\qquad
 a\le B_*\le 2^{\,2^{\,2^{92s}}}.\qedhere
\]
\end{proof}

\subsection*{The role of the three exponentials}
The shift bound $W$ is exponential in $g=2s$, our upper bound for the number of basic quantities. The power $D^{10D}$ in \eqref{end:combined} is then bounded by a double exponential in $s$. It bounds the \emph{logarithm} of the period ceiling for the odd inputs, which accounts for the third exponential. The choice $q=32$ serves a different purpose. It gives enough repetitions for the $3$-adic saving in Lemma~\ref{ss:saving} to cover both final endpoints. We make no claim of optimality for $92$.

Although $B_*$ is already an explicit integer expression in $s$, the larger tower has the advantage that one can invert it directly, as in Corollary~\ref{growth}. Neither expression gives a practical search range for the enumeration in Corollary~\ref{finite}.
\clearpage
\section{What the formal proof checks}\label{formal}

In the supplement, \code{End92.ordinary_rotation92} proves Theorem~\ref{main}. This declaration appears in \code{Rotation92.lean}. It takes four natural numbers $n,k,j,s$ and eight hypotheses, written here in the notation of Section~\ref{intro},
\[
\begin{gathered}
 n>0,\quad k>0,\quad C^k(n)=n,\quad
 \bigl(\forall\,r,\ 0<r<k\ \Longrightarrow\ C^r(n)\ne n\bigr),\\
 0<j,\qquad j<a,\qquad 1\le s,\qquad d(j)\le s.
\end{gathered}
\]
The conclusion is the literal bound on $a$ in \eqref{tower}. The functions defining $C$ and its iterates are \code{Collatz.step} and \code{Collatz.iterate}. The definition \code{oddCount} counts odd inputs by filtering the first $k$ ordinary times. The initial call to \code{strip} removes any leading even steps, and \code{fee} counts the divisions after each odd step.

There are two further checks on the statement. The term \code{certified_target92} is checked against \code{Target92}, a separately stated proposition. The theorem \code{ordinary_first_hits92} expresses the count directly through first odd times. In that formulation $\tau_0$ is the first odd time and $\tau_{i+1}$ the first odd time strictly after $\tau_i$. The gap is $\tau_{i+1}-\tau_i-1$. The proof in \code{V12Target.lean} supplies existence, uniqueness and equivalence, including the gap that crosses the end of the period.

\key{A boundary check.}
Start at $4$ in the ordinary cycle $4,2,1$. There is one odd input in $[0,3)$, at time $2$. The next is at time $5$, so the first gap is $5-2-1=2$. Stopping the list at time $3$ would lose that gap. The modular comparison in the theorem uses all $a$ letters even when the last is obtained in this way.

\key{Arithmetic dependency.}
The final step applies \code{rotation92_of_effective} to the imported proof \code{Theorems.schmidt_subspace_effective}. This discharges the arithmetic premise. The general theorem is due to Alp\"oge and an anonymous collaborator with Claude, in the Lean development simplified by Sernau with Claude \cite{abc}. Sutherland's verification record \cite{mit} concerns that arithmetic development. The application to cycles is in the present supplement.

\key{Scope of checking.}
All three results depend only on the axioms \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The proof package includes a driver for rebuilding the arithmetic and cycle modules with Lean~4.36.0, exporting the three roots and replaying their dependencies with Nanoda and Con-leche. The separate test module \code{V12Edges.lean} covers all starting phases of $1,4,2$ and the failure of an unrestricted return-time formulation.

The minimum, exclusion of a single mismatch, real logarithmic inversion and finite enumeration in Corollaries~\ref{growth} and~\ref{finite} are deductions in this text. Formal checking concerns the stated Lean propositions. It does not establish the accuracy of a prose presentation or the historical relationship between arguments.

\clearpage
\subsection{Reading the proof supplement}

The files below give entry points for comparing the argument with its formalization. The block indices $1,\ldots,n$ here correspond to $0,\ldots,n-1$ in Lean. The path index is a Boolean. A label identifies an occurrence even if another label takes the same numerical value.

\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}@{\hspace{.033\linewidth}}>{\raggedright\arraybackslash}p{.616\linewidth}@{}}
\toprule
\textbf{Source modules} & \textbf{Mathematical role}\\
\midrule
\code{Target92}, \code{V12Target} &
Ordinary iteration, least return, the word of halving counts and its description by first hits.\\[5pt]
\code{Cuts92}, \code{Paths92} &
The last mismatch of each turn, repeated cuts, common offsets and the two endpoint states.\\[5pt]
\code{Count92}, \code{ShiftExists92} &
Signed sums of prefix totals, the scale gap and the two nested sets of shifts.\\[5pt]
\code{Rows92}, \code{Evaluate92} &
Exact representative coefficients, clearing by $2^c$ and evaluation before and after subtraction.\\[5pt]
\code{Stable92}, \code{Dyadic}, \code{Cramer92} &
Stabilization of relation spans, independence by divisibility and coefficient bounds in a quotient basis.\\[5pt]
\code{Greedy92}, \code{Flags92}, \code{Joined} &
Basis selection and the rank of the intersection at a single threshold.\\[5pt]
\code{Saving}, \code{V13Log}, \code{V13Apply}, \code{Height92} &
Summation of the rank gains, product estimate and point height in the selected basis.\\[5pt]
\code{Rational92}, \code{Endgame92} &
Rational specialization and the contradictory short integral relation.\\[5pt]
\code{Growth92}, \code{Tower92} &
Integer cutoffs and the last comparison with the tower.\\[5pt]
\code{Integration92}, \code{Rotation92} &
Both bases in the same quotient and discharge of the arithmetic premise.\\
\bottomrule
\end{tabular}
\endgroup

A useful distinction in reading the code concerns the order of the axes. In the increasing scan a sorting key puts the endpoints first, followed by the blocks in order of $v_i+1$. Their actual weights remain $0$ and $v_i$. Likewise, the coefficient bound defining the quotient applies to the integral generators of a relation space. Its rational span need not satisfy any coefficient bound.

The supplement lists the required public dependencies and provides commands for an offline run with those dependencies installed. Independent replay checks exported proof terms. As with any such check, the interpretation of the definitions, the foundations, the exporter, the checkers and the computing environment matter.
\par{\sffamily\footnotesize\href{https://github.com/quadwuas-code/collatz-rotation-distance/releases/tag/v1.0}{\textbf{Rotation92-Lean.zip}}\quad{}SHA-256\enspace\texttt{cf50174320901cef4cf40146e0986802b1c8fd129e1ce8a1e701497438d6da3d}\par}
\subsection*{Author contributions}
Sami Gashi directed the extension of Paper~I's results from five or six mismatches to every fixed mismatch bound. He contributed mathematical ideas, chose proof strategies and coordinated parallel AI-assisted investigations. He challenged proposed arguments, revised the proof and edited the manuscript. He personally checked and understood the full argument.

\subsection*{Use of AI}
Gashi used OpenAI systems extensively to develop the mathematics, write the Lean proofs, test arguments, search the literature and prepare the manuscript and software. Separate Codex sessions compared the written and formal statements, rederived constants and checked the proof for gaps. No external human verification or peer review is claimed.
\clearpage
\section*{Notation index}
\phantomsection
\addcontentsline{toc}{section}{Notation index}
\markboth{Notation index}{}
The right column points to the relevant section or formula. In particular, the two counts denoted by $e_i$ and $e$ have different roles. Only the former are letters of the circular word.

\newcommand{\entry}[3]{#1 & #2 & #3\\[4pt]}
\newcommand{\grouphead}[1]{\multicolumn{3}{@{}l}{\color{accent}\sffamily\bfseries #1}\\[4pt]}
\begingroup
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.22\linewidth}@{\hspace{.02\linewidth}}>{\raggedright\arraybackslash}p{.63\linewidth}@{\hspace{.02\linewidth}}r@{}}
\toprule
\grouphead{Cycle and comparison}
\entry{$k,a,b$}{Least ordinary period, odd inputs and halvings}{\eqref{tr:period}}
\entry{$x_i,e_i$}{Odd input and ensuing number of halvings}{\S\ref{intro}}
\entry{$d(j),d_{\min},s$}{Shift distance, minimum distance and integer cap}{\S\ref{intro}}
\entry{$q,A,B,n$}{Turns, total odd moves, total halvings and blocks per path}{\S\ref{tr:section}}
\entry{$L_i,v_i,u_{ir}$}{Block length, odd moves after it and earlier halvings on path $r$}{\eqref{tr:tail}}
\entry{$X_{ir},Z_r$}{Odd state at the start of the block and final endpoint}{\eqref{tr:tail}}
\entry{$C_i,E_i,D_i$}{Common offset, preterminal excess and $3^{v_i}C_i$}{\eqref{tr:cost}}
\entry{$T_{irm},W_{irm}$}{Scaled full row and suffix starting at block $i$}{\eqref{tr:rows}}
\entry{$\Delta_{im}$}{Difference of the two suffixes at the same shift}{\eqref{tr:pair}}
\midrule
\grouphead{Powers of two and relations}
\entry{$\mathcal G,S_\ell$}{Generators and sums of at most $\ell$ generators}{\eqref{tr:generators}}
\entry{$g,p,W,D,t$}{Basic count bound, depth, shift count bound, dimension bound and product parameter}{\eqref{dy:parameters}}
\entry{$c,R(c),\rho$}{Width, separation scale and representative map}{\S\ref{dy:section}}
\entry{$I,S,e$}{Inner shifts, all representatives and $|S|$}{\S\ref{dy:section}}
\entry{$F,N,N_h$}{Free space, its dimension and span of relations at cutoff $h$}{\S\ref{dy:section}}
\entry{$V,d$}{Quotient $F/N_h$ and its dimension}{\eqref{dy:dimension}}
\entry{$h,h',J$}{Two stable cutoffs and the coordinate budget $J(h)$}{\eqref{dy:budgets}}
\midrule
\grouphead{Weights and heights}
\entry{$\mathcal B,\mathcal C$}{Increasing and decreasing greedy bases}{\S\ref{ss:bases}}
\entry{$d_i,P_z,Q_z$}{Count of retained axes of block $i$ and spans at threshold $z$}{\eqref{ss:layers}}
\entry{$x,P$}{Vector of selected values and unnormalized local product}{\S\ref{ss:bases}}
\entry{$H$}{Projective height of $x$}{\S\ref{ss:arithmetic}}
\entry{$R_0,\eta$}{Distinct forms and bound on their logarithmic heights with $1$ adjoined}{\S\ref{ss:arithmetic}}
\entry{$C_*,T_*$}{Uniform bounds for the separation and height parameters}{\eqref{dy:cutoffs}}
\entry{$B_*$}{Intermediate ceiling $64C_*T_*$}{\eqref{dy:large}}
\bottomrule
\end{tabular}
\endgroup
\clearpage
\begingroup
\fontsize{10}{13.25}\selectfont
\setlength{\parskip}{0pt}
\phantomsection

\endgroup
\end{document}